\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,geometry,booktabs,tabularx}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\newcommand{\PaperFullLeanAssuranceStatus}[1]{%
  \PaperAssuranceStatus{\textbf{All proved results in this paper are formalized and verified in Lean.} #1}}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Prescribed first exchanges in SI-orderings of complementary spanning trees},pdfauthor={Robert Barritz}}
\PaperTitle{Prescribed first exchanges in SI-orderings of complementary spanning trees}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{21 December 2026}
\begin{document}
\PaperTitleBlock

\begin{abstract}

For two complementary spanning trees, a subsequence-interchangeable (SI) ordering pairs their edges so that replacing any interval of source-tree edges by their mates leaves a spanning tree. We study the stronger question of prescribing both physical edges in the first exchange. A symmetric exchange at either end of an SI ordering must have a forward orientation: the partner-tree path crosses the source fundamental cut in the direction of the proposed exchange. We give constructive, computer-assisted proofs that every forward symmetric pair can begin an SI ordering when the source has at most three nonleaf vertices, or four nonleaf vertices forming a star. Conversely, every source tree of diameter at least five has a Hamilton-path partner and a forward symmetric pair which cannot begin any SI ordering, although the same source edge has a different admissible first mate. The universal prescribed-pair property is hereditary under source contraction when opposite-colour parallel edges are admitted. In particular, for sources with at most four nonleaf vertices, the property is equivalent to diameter at most four.

\end{abstract}
\PaperFullLeanAssuranceStatus{The checks use Lean 4.19.0 and cover the stated one-edge contraction formulation. The graph terminology and the iterated interpretation of contraction are explained in prose. Proof files and kernel-check records accompany the paper. The results remain provisional pending the remaining assurance requirements. No qualified human mathematical examination is recorded.}

\section{Conventions and main result}

We use undirected graphs on a finite nonempty vertex set $V$. Edges have physical labels. Two spanning trees $A$ and $B$ have disjoint label sets, even when an $A$-edge and a $B$-edge have the same unordered endpoint pair. The partner $A$ supplies the FIRST edges, and the source $B$ supplies the SECOND edges. Set $r=|V|-1$. A word $W=((a_1,b_1),\ldots,(a_r,b_r))$, using every edge of each tree once, is called SI if

\[B-\{b_i,\ldots,b_j\}+\{a_i,\ldots,a_j\}\]

\noindent is a spanning tree for every $1\le i\le j\le r$. The empty interval gives $B$. Each paired position $(a_i,b_i)$ is called a token. A legal prefix is a partial word using distinct labels of the two trees whose every nonempty interval satisfies the same tree condition against the full source $B$. Reversing a complete paired word preserves the interval condition.

This is the source-based SI condition considered by Baumgart \cite{ref1} and by Garamvölgyi, Mizutani, Oki, Schwarcz and Yamaguchi \cite{ref2}. Baumgart's conjecture that all complementary spanning-tree pairs have an SI ordering \cite[Conjecture 8]{ref1}\cite[Conjecture 1.3]{ref2} asks for existence. Here we ask which prescribed exchanges can occur first. Prescribing an individual source edge, as in the author's earlier terminal-access work \cite{ref3}, leaves its mate free.

A pair $(a,b)$ is symmetric if both $A-a+b$ and $B-b+a$ are trees. For $b$ with endpoints $s,t$, traverse the unique $A$-path from $s$ to $t$. Symmetry says this path contains $a$ and that $a$ crosses the two shores of $B-b$. Orient $a$ as $x\to y$ in that traversal. The pair is forward if $x$ is on the $s$ shore of $B-b$, and $y$ on the $t$ shore. Reversing the orientation of $b$ leaves this criterion unchanged.

Write $U(B)$ for the assertion that, for every partner $A$ with distinct physical labels and every forward symmetric pair $(a,b)$, there is a full SI ordering beginning with $(a,b)$. Call a vertex of $B$ of degree at least two a hub, and write $q(B)$ for their number. A source is minimal excluded if $U(B)$ fails but $U(B/e)$ holds for every edge $e$ of $B$.

\textbf{Theorem 1.} The following assertions hold.

(i) A terminal pair of every SI ordering is forward and symmetric.

(ii) $U(B)$ holds if $q(B)\le 3$, and if $q(B)=4$ and the induced nonleaf subtree is a star.

(iii) If $B$ has diameter at least five, there is a Hamilton-path partner $A$ such that the coloured union is simple, and a forward symmetric pair $(a,b)$ which is not the first pair of any SI ordering. There is an SI ordering beginning with $b$ and a different mate. In the constructed pair there is also a legal prefix beginning with $(a,b)$ and leaving precisely four tokens unassigned.

(iv) If $U(B)$ holds, then $U(B/e)$ holds for every edge $e$ of $B$. Hence, among sources with $q(B)\le 4$, $U(B)$ holds precisely when the diameter is at most four. The path on six vertices is a minimal excluded source under contraction; any minimal excluded source which is not isomorphic to the six-vertex path has diameter four.

The rank-zero case in (i)–(ii) is vacuous. Terminal means first or last, by reversal.

Readers can test the marked-tree certificate construction on other families of source trees with a bounded number of nonleaves, subject to a new qualification of their query domains. The palettes in Sections~3 and~4 make the certificate size independent of subdivision length. The six-vertex example in Section~5 illustrates a separate technique for extending an obstruction to every source containing a fixed subtree.

The proof has two complementary constructions. Section 2 follows the endpoint associations along successive mixed two-component forests. Sections 3–4 use bounded marked trees to build the whole order, no matter how long their edges are subdivided. This is the main positive argument. Section 5 shows that a six-vertex obstruction survives extensions to a Hamilton-path partner of any long source. Section 6 derives contraction heredity and the classification.

\section{The direction of a terminal exchange}

We use two elementary facts about a tree $T$. Deleting any edge yields a spanning forest with exactly two components. An edge joins those components precisely when inserting it restores a tree.

\textbf{Lemma 2.} Suppose $F$ and $F'$ are two-component spanning forests with $F'=F-d+e$, with both distinguished edges $xy$ and $st$ joining the components of each forest. If $s$ and $x$ belong to the same component of $F$, then they belong to the same component of $F'$.

\textbf{Proof.} The paths within $F$ from $s$ to $x$ and from $t$ to $y$ are in different components. At most one of these paths uses $d$. At least one endpoint association therefore survives in $F-d$ and in $F'$. Since each distinguished edge crosses the new cut, the other association follows. $\square$

Let the first pair of an SI word be $(a,b)$, and put \[F_k=B-b-\{b_2,\ldots,b_{k+1}\}+\{a_2,\ldots,a_{k+1}\},\qquad 0\le k\le r-1.\] Both $F_k+a$ and $F_k+b$ are trees by the intervals $[1,k+1]$ and $[2,k+1]$, including the empty interval. Thus $F_k$ has exactly two components, crossed by both $a$ and $b$. At $k=0$ its cut is that of $B-b$; at $k=r-1$ it is the cut of $A-a$. Applying Lemma 2 at each step proves that the endpoint associations agree in these two cuts. The singleton and complementary interval also prove symmetry. Agreement means exactly that the $A$-path from $s$ to $t$ crosses the source cut forward along $a$. This proves Theorem 1(i), including rank one.

\section{A uniform finite certificate construction}

The positive proof separates the size of a marked graph from physical path lengths. It works directly with trees and keeps labels throughout.

\subsection{Marked trees and subdivisions}

Let $M$ be a finite marked set, $S,T$ two trees on $M$, and $K\subseteq M$ a cap alphabet. Subdivide each edge of $S$ into a physical path of any positive length. A new vertex $z$ on a path is a source leaf. Its unique source edge $zc(z)$ is called its spoke, and its other endpoint $c(z)\in K$ its cap. The source $T$ retains all its marked edges. Some edges of $S$ may be frozen, meaning their physical paths have length one.

Choose a bijection \ensuremath{\pi} between the marked edges such that the endpoints $x,y$ of each oriented $S$ edge lie on opposite sides of $T-\pi(xy)$. Let $Q$ be the shore containing $x$. The left palette is $(Q\cap K)\cup\{x\}$, and the right palette is $((M-Q)\cap K)\cup\{y\}$. A frozen edge has singleton palettes \{$x$\},\{$y$\}.

Read the cap sequence along the path from $x$ to $y$, assigning the endpoint marks their own names. The first passage from $Q$ to its complement selects one physical FIRST edge; match it with \ensuremath{\pi}(xy). Call this the anchor. Deleting the anchor divides the path into two banks rooted at $x,y$. For each new vertex, pair its parent edge towards its marked root with its original source spoke.

\subsection{Connector test}

Choose for each bank either BEFORE, from anchor to marked root, or AFTER, from marked root to anchor. Place the two BEFORE banks, the anchor, and the two AFTER banks in that order, omitting empty banks. Concatenate the blocks in a specified anchor order.

\textbf{Lemma 3 (uniform expansion).} For every nonempty consecutive anchor interval, remove from $T$ the source mates of those anchors. Add one connector for each selected anchor, with endpoints chosen independently as follows. A BEFORE bank at the first anchor of the interval permits its entire palette. An AFTER bank at the last anchor permits its entire palette. Every other endpoint is its marked root. Suppose every such marked connector graph is a tree. Then the physical word is SI for every subdivision and cap assignment. If the two banks at the first anchor are AFTER, its token is first. If its segment is frozen, its prescribed physical FIRST label is retained.

\textbf{Proof.} Fix any physical interval. Select its nonanchor tokens. The selected parent edges and the unselected source spokes give exactly one outgoing edge from each unmarked vertex, directed either towards its fixed marked root along the segment, or directly to its cap. These arrows terminate at marks: nonmarked parent steps strictly decrease the distance along their bank, and a spoke ends at a mark. Consequently the undirected subgraph is a forest with exactly one mark per component. Indeed the terminal mark is constant across every edge, every vertex connects to its terminal mark, and there is one distinct physical edge per nonmark. Contract its components.

If the interval selects no anchor, the connectors are the original $T$. Otherwise the anchors selected form a consecutive interval. Every intermediate anchor block is wholly selected. A partial or wholly unselected BEFORE bank in the first block omits its anchor-nearest token, so the relevant anchor endpoint reaches its original cap. A complete bank takes that endpoint to its marked root. The analogous fact holds for a partial or wholly unselected AFTER bank in the last block. The first-exit choice puts these two alternatives in the indicated palette. This also holds for an interval with just one anchor, with both boundary rules. Selections in other segments cannot change the relevant roots, since parents stay in their segment and spokes terminate at marks.

The mixed physical graph is a tree precisely when the connector graph is a tree: contraction of the rooted forest preserves connectivity, and the forest and connectors have respectively $|V|-|M|$ and $|M|-1$ distinct physical edges. The hypothesis thus proves the interval tree property. The pairing is bijective because each segment has one anchor and one remaining FIRST edge per unmarked vertex. $\square$

The finite test uses all Cartesian choices, a sufficient condition even if some choices cannot co-occur physically.

\subsection{Removing unused branches}

\textbf{Lemma 4.} Let $C$ be a subtree of $A$ containing every nonleaf of $B$. Assume each vertex outside $C$ has a source spoke to a vertex of $C$. Root the FIRST components outside $C$ at their attachments to $C$; pair each outside vertex's FIRST parent edge with its source spoke. These tokens can be shuffled in any order into an SI word for the two trees restricted to $C$, preserving the order of the internal tokens.

\textbf{Proof.} For every subset of the outside tokens, selecting the corresponding parent edges and retaining the other spokes produces the rooted forest of Section~3.2 with one root in $C$ per component. Each physical interval restricts to a consecutive or empty SI interval on $C$, so adding that forest preserves the tree property. $\square$

A source spoke $b=zh$ at a leaf $z$ has a unique symmetric mate: the first $A$-edge on the path from $z$ to $h$. It is forward. If $z$ lies outside $C$, Lemma 4 can place its token first once an SI word on $C$ has been constructed. If $z$ lies inside the marked hull, a successful prescribed-source-edge construction necessarily preserves this same mate.

\section{Positive cases with at most four hubs}

The decisive step is to enumerate marked problems rather than physical trees. The number of marks has an absolute bound, while the number of physical subdivisions and outside leaves is unrestricted. We describe the exact domain below.

For at least two nonleaves, let $H$ be their vertex set. The induced tree $B[H]$, called the backbone, is connected, and every other vertex has a single spoke to $H$. Let $C$ be the minimal subtree of $A$ spanning $H$. Every leaf of $C$ belongs to $H$. For $h=|H|$, the hull $C$ has at most $h-2$ branching vertices outside $H$: the sum of degrees minus two in a nontrivial tree is \ensuremath{-}2. Mark $H$ and these branching vertices, and suppress the remaining degree-two vertices of $C$. This gives a marked FIRST tree, with each auxiliary mark retaining its genuine source spoke. The source backbone and these auxiliary spokes give a marked SECOND tree. Lemma 4 restores outside branches.

For a prescribed backbone pair, the physical mate $a$ lies on the FIRST path between the endpoints of $b$. Both endpoints are in $H$, so this path, including $a$, lies in the hull $C$. Mark both of its endpoints and freeze the exact edge. The symmetric-forward condition survives suppression: the shores of $B-b$ on retained marks agree, and the relative $A$-path orientation at $a$ is unchanged. There are at most six marks for $h\le3$, and eight for $h=4$. A spoke target inside $C$ can be handled by marking its leaf endpoint, if necessary, and leaving the mate free by the uniqueness observation. The cap alphabet is $H$ throughout.

The cases with fewer than three hubs fit the same three-mark domain whenever $|V|\ge3$. For a star, distinguish its hub and two leaves; for a double star, distinguish both hubs and one leaf. In these padded cases, $H$ denotes the set of distinguished marks. The three distinguished vertices induce a SECOND path, and every other vertex is a SECOND leaf capped in the distinguished set. All the hull and expansion arguments use this latter property, so the end marks need not themselves be nonleaves. When $|V|\le2$ the conclusion is immediate (at most one token). For three actual hubs the construction includes the possible nonhub degree-three junction. Source backbone coordinates may be fixed up to relabelling. The finite qualification for these sources and the four-hub star uses the same normalized domain construction described next.

For four hubs forming a star, its nonleaf subtree is the star on the distinguished marks. The marking procedure is identical, allowing up to two extra branching marks before the endpoints of a prescribed mate are retained. Every newly retained mark keeps its own source spoke.

\subsection{Exact normalized domain}

Number the distinguished marks first, the remaining branching marks next, and the additional degree-two marks last. Let $m$ denote the number of distinguished marks (three or four, after any padding), and $n$ the number of all marks, and $\ell$ the number of additional degree-two marks. The normalized domain is

\[m+\ell\le n\le 2m-2+\ell,\qquad 0\le\ell\le 2.\]
Indeed, the degree sum of the marked FIRST tree satisfies $2(n-1)\ge m+3(n-m-\ell)+2\ell$, which gives the upper bound.

Use $m=3$ with backbone 01,12, or $m=4$ with backbone 01,02,03. The marked FIRST tree has the following degree constraints:

\begin{itemize}
\item vertices $0,\ldots,m-1$ have degree at least one;
\item any other vertex before $n-\ell$ has degree at least three;
\item the last $\ell$ vertices have degree exactly two.
\end{itemize}

Its edges are listed in lexicographic order, with their smaller endpoint first. All possibilities for the marked SECOND tree are obtained by appending the spokes $(v,c_v)$ for $v=m,\ldots,n-1$, separately choosing each $c_v$ from $0,\ldots,m-1$. The backbone labels precede the spokes, which are listed by their leaf endpoint. A query is a source label $b$ and, in the prescribed-pair case, a required FIRST label $a$.

The enumeration of queries above each FIRST/SECOND choice is as follows.

\begin{center}\small\begin{tabularx}{0.98\linewidth}{lXX}\toprule
\textbf{Additional marks $\ell$} & \textbf{Source-only query} & \textbf{Prescribed pair query}\\\midrule
0 & any source label & backbone $b$, any FIRST $a$ passing forward test\\
1 & the last source spoke & backbone $b$, incident FIRST $a$ at last mark, passing forward test\\
2 & none & backbone $b$, edge joining the last two marks, passing forward test\\
\bottomrule\end{tabularx}\end{center}

For $\ell=2$ we may also order the last two marks so that the other neighbors of these marks are in increasing order. Those neighbors are distinct since there is no triangle in the FIRST tree. This is the restriction used by the enumeration. All these index conventions are achieved by relabelling and reorienting actual retained edges; no physical label is identified with another.

For $\ell=1$ in the mate-free domain the added mark is the leaf endpoint of a source spoke that was not already marked. It lies inside the FIRST hull, so its FIRST degree is exactly two. For the prescribed backbone pair, each missing endpoint of its physical mate is such a degree-two mark. When both are missing they are adjacent and their external marked neighbors are distinct. Freezing the segment joining the endpoints of the physical mate preserves precisely that label. For an outside source spoke, Lemma 4 first needs an SI word on $C$. Choose any backbone edge $b'$ and use a certified source-only query with $\ell=0$ and target $b'$. Lemma 3 then produces an SI word on $C$. Insert the outside tokens with Lemma 4, placing the token of the prescribed spoke first. The unique-mate observation ensures that the FIRST label of this token is the prescribed one. Together these cases exhaust the prescribed exchanges.

The table's forward test uses the two fundamental cuts of the indexed trees: both pairs of endpoints must cross the relevant cut, and the first endpoint of $b$ must be associated with the same endpoint of $a$ in both cuts. This is equivalent to the definition in Section 1. Suppression preserves these associations because the deleted FIRST edge is frozen and the source backbone remains physically intact.

\subsection{Qualification and lifting}

The finite certificates have four kinds of data. The two labelled trees and optional frozen label identify the query; a permutation pairs the marked FIRST and SECOND labels; another permutation orders the anchors; and two bits per anchor give its bank directions. Qualification verifies that both marked graphs are trees, the two label lists are permutations, each anchor crosses its matched source cut, its target and frozen label are at the head as required, the first banks are AFTER, and every connector choice for every consecutive anchor interval is a tree.

For a small example, take marks $0,1,2$, with FIRST edges $01,02$ and SECOND edges $01,12$ (the two copies of $01$ are distinct labels). Match $01$ to $01$ and $02$ to $12$, in that order, with all banks AFTER. In the first block, the root palettes are $\{0\}$ and $\{1,2\}$; in the second they are $\{0,1\}$ and $\{2\}$. The one-anchor connector tests leave respectively the source edges $12$ and $01$ and every permitted connector joins their two components. When both anchors are selected, the first connector must be $01$ and the second can be $02$ or $12$, both giving trees. This is one qualified marked program.

Subdivide FIRST edge $02$ through a new vertex $z$ capped at mark $1$, so its SECOND spoke is $z1$. The first exit from the $\{0,1\}$ shore toward $2$ is the physical edge $z2$. The left bank consists of the remaining edge $0z$. The resulting physical word is
\[(01,01),\ (z2,12),\ (0z,z1).\]
If an interval selects the second anchor but omits the final token, $z$ remains connected to its cap $1$ by $z1$. Selecting that final token instead attaches $z$ to mark $0$. These two possibilities are exactly the left connector palette of the second anchor. The same root-or-cap argument covers segments of arbitrary length. The example can be checked directly without an implementation; the complete finite qualification below supplies the choices for general normalized inputs.

The domain sizes and complete certificate counts are shown in Table 1. The FIRST-tree counts precede the query filters. In particular, for $\ell=2$ they include trees in which the last two marks do not give an admissible frozen edge.

\begin{center}
\small
\begin{tabular}{ccrrr}
\toprule
$m$ & $(n,\ell)$ & FIRST trees & Source-only queries & Prescribed-pair queries\\
\midrule
3 & (3,0) & 3 & 6 & 6\\
3 & (4,0) & 1 & 9 & 6\\
3 & (4,1) & 6 & 18 & 20\\
3 & (5,1) & 3 & 27 & 26\\
3 & (5,2) & 18 & 0 & 16\\
3 & (6,2) & 12 & 0 & 24\\
\multicolumn{3}{r}{$m=3$ total} & 60 & 98\\
\midrule
4 & (4,0) & 16 & 48 & 48\\
4 & (5,0) & 13 & 208 & 162\\
4 & (6,0) & 6 & 480 & 324\\
4 & (5,1) & 48 & 192 & 222\\
4 & (6,1) & 52 & 832 & 870\\
4 & (7,1) & 30 & 1920 & 1872\\
4 & (6,2) & 192 & 0 & 234\\
4 & (7,2) & 260 & 0 & 1008\\
4 & (8,2) & 180 & 0 & 2304\\
\multicolumn{3}{r}{$m=4$ total} & 3680 & 7044\\
\bottomrule
\end{tabular}
\par\smallskip Table 1. The fifteen normalized domains and their query counts.
\end{center}

\textbf{Proposition 5 (finite qualification).} Every query in these fifteen domains admits a qualified marked program. For $m=3$ and $m=4$, the suites contain 158 and 10,724 programs and 4,044 and 762,141 connector-graph tests, respectively.

\textbf{Proof (finite verification).} In each domain the enumeration chooses sorted edge subsets, retaining exactly the required degree-bounded trees, and applies the source and query rule above. A complete finite result requires a qualifying program for every key; the supporting Lean development proves list coverage by equality with the program keys. For the eight-mark domain the lower degree bounds sum to $14=2(8-1)$, so every tree in the domain has exactly those degrees. This sharpens the enumeration without dropping any eligible tree. The domain proof uses a safe pruning criterion: no branch containing a degree-feasible tree is pruned. Each certificate is tested by a proved spanning-tree checker, which operates on physical edge occurrences. The alternative certificate checkers reduce repeated component calculations, with their soundness deduced from the same tree predicate. The checked coverage theorems for the two suites are \texttt{coverage\_three} and \texttt{coverage\_four}; their hypotheses and links to the literal tests are given in the theorem map. This establishes the proposition. $\square$

The program and connector-test counts were independently reproduced during the manuscript review.

\textbf{Proof of Theorem 1(ii).} Handle at most one edge directly, and otherwise form the marked hull as above with three distinguished marks or the four-hub star. For a backbone target, Proposition 5 gives the program with the exact mate frozen. Lemma 3 preserves this physical FIRST label. For an inside spoke, the source-only program yields the required mate by uniqueness. For an outside spoke, the source-only backbone query on the unaugmented hull supplies the inner word to which Lemma 4 applies. In all three cases restore every outside token using Lemma 4, preserving the specified first pair. Thus $U(B)$ holds for all the specified sources at arbitrary rank. Theorem 1(i) gives necessity of forward symmetry. No empirical test at bounded physical rank is used for this lifting. $\square$

\section{A uniform obstruction on long source trees}

Consider the source path $B$ on vertices 0,1,2,3,4,5 with order 5–0–1–2–3–4. Let $A$ be the path 1–3–5–4–0–2. Prescribe $a=45$ and $b=12$. The $B-b$ shores are \{0,1,5\} and \{2,3,4\}. The $A$-path from 1 to 2 traverses $a$ from 5 to 4, hence the exchange is forward and symmetric.

A possible next token $(d,e)$ must pass both the singleton and the first-two-token tests. Equivalently, $e$ must lie both on the $B$-path between the endpoints of $d$ and on the corresponding path in $G=B-12+45$. The table lists their labels.

\begin{center}\small\begin{tabularx}{0.98\linewidth}{lXX}\toprule
\textbf{$d$} & \textbf{$B$ path} & \textbf{$G$ path}\\\midrule
02 & 01,12 & 50,45,34,23\\
04 & 01,12,23,34 & 50,45\\
13 & 12,23 & 01,50,45,34\\
35 & 23,12,01,50 & 34,45\\
\bottomrule\end{tabularx}\end{center}

The only eligible $e$ are remaining labels of $B$; none occurs in both columns for its $d$. This proves exclusion of every complete SI word beginning with the prescribed pair without selecting any fixed matching.

There is a complete SI word beginning with the source label 12 and another mate:

\[(02,12),\ (13,23),\ (04,01),\ (35,50),\ (45,34).\]

The fifteen nonempty intervals can be checked directly from this word. The Boolean interval tests are also checked in \texttt{MP08Seed.lean}.

Now take any $B$ containing a path of length five, on $V_0$. The induced source tree on $V_0$ is that path. Use the preceding $A$ on $V_0$. Add outside vertices in increasing $B$-distance from $V_0$, each with its unique earlier $B$-parent. Extend $A$ by attaching the new vertex to either endpoint of its current path that differs from the $B$-parent. Such an endpoint always exists. This preserves the Hamilton path and avoids parallelism in the union.

The old $A$ labels must match old $B$ labels in every SI word: the singleton exchange requires the $B$-mate to lie on the $B$-path between the ends of its $A$-edge, and each such path remains in $V_0$. Since the counts agree, all old labels match internally. A consecutive projected interval of old tokens can be realized as the internal part of a full physical interval. On $V_0$, the resulting physical mixed graph contains five edges and is acyclic, as a subgraph of a tree. It is therefore a tree. Restricting the full SI word to the five old pairs would be an SI word of the seed. If the full word began with (45,12), the projection would begin with that same pair, a contradiction.

The old forward symmetric pair remains forward and symmetric, since the extensions are pendant in both colours and do not alter the old paths or their shore associations. Pair each outside $A$-parent edge with the corresponding $B$-parent edge. For every subset, the outside graph is a rooted forest on $V_0$: each outside vertex chooses one edge towards an earlier vertex in the extension order. This lifts the alternative old SI word to the full pair. It also shows that the forbidden singleton followed by all the outside tokens is a legal prefix. Its length is $|V|-5$, with four remaining tokens, and no full SI ordering extends that prefix. This proves Theorem 1(iii).

\section{Contractions and classification}

Let $e$ be a physical $B$-edge. Suppose $U(B)$ holds. For any partner tree on $B/e$, lift it to the original vertex set by splitting the contracted vertex, distributing its incident partner labels across the two original vertices, and adding a distinct partner copy $a_e$ of $e$. The expanded partner is a tree. Every path between old vertices projects, after collapsing the new edge if it occurs, to its original path. For each $B$-edge other than $e$, both ends of $e$ are on the same fundamental shore. Therefore an old forward symmetric pair lifts to a forward symmetric pair, with the same physical labels.

By $U(B)$, choose a full word starting with this lifted exchange. The singleton test forces $a_e$ to match $e$, since its original source path consists of $e$ alone. Delete that token. For any consecutive interval in the projected word, take the physical interval spanning it before deletion. The mixed tree contains exactly one of $e$ and $a_e$; contract that copy, recovering precisely the quotient interval. Thus the projected word is SI and retains the prescribed first pair. This proves $U(B/e)$. The use of the opposite-colour parallel pair is explicit here. The definition of minimal excluded uses this one-edge statement. In ordinary contraction terminology, repeated applications give the same minimality condition for every proper contraction.

Trees with at most three nonleaves have diameter at most four. If there are exactly four nonleaves, their induced tree is a path or a star, with corresponding diameters five and four in $B$ (the two endpoints of a longest nonleaf path each have a leaf neighbour). The positive and negative results therefore prove the claimed classification.

Every one-edge contraction of the six-vertex path has at most three nonleaves, so that path is minimal excluded. If a source has diameter at least five and is not the six-vertex path, choose five successive edges of a longest path. There is an edge outside those five whose contraction preserves the five-edge path. This one-edge contraction violates $U$ by Theorem 1(iii). A tree with at least three nonleaves has a path of two edges in its induced nonleaf tree. Extending it at each end as far as possible yields a path of length at least four. Thus a source of diameter at most three has at most two nonleaves and satisfies $U$ by Theorem 1(ii). The only possible further minimal excluded sources consequently have diameter four.

\section{Scope, further extensions, and assurance}

\subsection{Scope and open questions}

The diameter-four sources with more than four nonleaves are not classified here. The obstruction concerns a prescribed pair, even though the source edge alone can start an SI word in the exhibited pairs. It remains unknown whether any diameter-four source is excluded. Baumgart's universal graphic SI existence conjecture remains open. The author's earlier distance-eight result \cite{ref9} concerns existence without a prescribed pair. Beyond graphic and cographic matroids, Garamvölgyi et al. \cite[Theorem 4.2]{ref2} show that the regular matroid $R_{10}$ fails SI existence.

\subsection{Prior work and contribution}

Baumgart's double-leaf and decomposition operations \cite[Theorems 5.6 and 5.8]{ref1} give rooted extension and interleaving of separately obtained SI orderings. The interval projection needed here is proved in Sections~5 and~6. His boundary-edge problem concerns an individual edge with free mate. Related results concern unique symmetric exchanges \cite{ref10,ref11} and serial exchanges \cite{ref12}. Bérczi, Mátravölgyi and Schwarcz \cite[Theorems 1.2 and 4.3]{ref13} establish full serial exchange for regular matroids and, in the graphic case, allow a prescribed edge to be exchanged last with its mate freely chosen. Their serial-exchange condition keeps both current bases valid after each successive exchange. The present prescribed-pair problem also requires every interval to pass the tree test and fixes both edges of the first pair. Our prescribed-pair orientation and source-wide long-path obstruction, together with the marked certificate construction for bounded nonleaf backbones, are the focal claims. The author's earlier free-mate paper \cite{ref3} and work on attachment \cite{ref4} and nonlocal repair \cite{ref5} concern different quantified questions. The bounded prior-art searches on 20–22 December 2026 located no exact external theorem with the present classification. Hörsch et al. \cite[Remark 5.16]{ref8} observe that SI-orderings for every basis pair of a matroid imply the proximity property there; universal SI-orderability for arbitrary matroids would also imply Gabow’s serial-exchange conjecture. Access to one of the aiXiv catalogues remained partial. The search record specifies this limitation.

\subsection{Research standard, status and verification}

The author's own published AI Assisted Mathematical Research Public Release Standard (AIM-R, v2.6, editorial edition~2 \cite{ref6}) governs this paper. The exposition follows the organization and readability guide \cite{ref7}. The claims in Theorem~1 and their essential lemmas are candidate results verified in Lean. Exact-source builds and separate kernel replays cover all 1,659 modules across three receipt groups on two machines. The principal proofs use only Lean's standard logical axioms. No single end-to-end build was performed on the final source. The public archive includes sources and replay records; its portable archive verifier checks consistency of those records. The recorded compiled objects are omitted. The formal minimal-excluded result uses one-edge contraction, as stated here. The correspondence between standard graph terminology and the Lean definitions and the customary iterated interpretation of one-edge heredity are explained in prose.

The support report records the separate Claude examinations and the subsequent OpenAI GPT-6.2 examination. Independently generated checks reproduced all 10,882 certificates and the GPT review additionally tested 1,433,118 physical intervals. Claude review builds included alternative proof terms and, in one case, stubs. The GPT reviewer checked the exact source statements and verification records but had no Lean toolchain. These examinations supplement the original exact-source builds and full kernel replays. The support report records their scopes and limitations. The claim and verification status of each result is recorded in \nolinkurl{assurance/CLAIM_STATUS.md}.

\subsection{AI assistance and actual human assessment}

ChatGPT contributed to the original marked certificate mathematics, Codex to the proof development and Lean formalization, and Claude and ChatGPT to earlier mathematical examinations. The author directed the research and preparation and is responsible for the paper and its corrections. Claude Opus 5.5 and 5.6 performed further mathematical and formal-correspondence examinations in separate sessions; the initial reviewer also performed a focused recheck. A subsequent separate-session OpenAI GPT-6.2 review examined the corrected manuscript and independently reproduced the finite certificate qualification. Earlier assurance disclosures were visible to that reviewer. The support report records the scopes and limitations of these examinations. No qualified human mathematical examination is recorded.

\subsection{Comments and Corrections}

Comments, questions and suggested corrections are welcome through the research feedback form at \mbox{\url{https://tally.so/r/XxVr7O}}. Please identify the paper version and relevant statement or page. The author will preserve released editions and link substantive corrections to the versions affected.

\end{document}